\documentclass[11pt]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=NavyBlue,citecolor=NavyBlue,urlcolor=NavyBlue,pdfauthor={Tyler Wildberger},pdftitle={Six-Kernel ByteArray Radii-Polynomial Reflection, Conditional Banach Triplicity, and Self-Similar 3D Navier-Stokes Diagnostics}]{hyperref}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\title{\textbf{Six-Kernel \texttt{ByteArray} Radii-Polynomial Reflection, Conditional Banach Triplicity, and Self-Similar 3D Navier--Stokes Diagnostics}}

\author{Tyler Wildberger\\
\small Independent Researcher, Brooklyn, NY\\
\small ORCID: \href{https://orcid.org/0009-0004-8896-0539}{\texttt{0009-0004-8896-0539}} \quad\textperiodcentered\quad \href{https://twildberger.ai}{\texttt{https://twildberger.ai}}}

\date{December 21, 2026}

\begin{document}
\maketitle

\begin{abstract}
In self-similar variables $u(t,x) = (\pm t)^{-1/2} W\bigl(x / \sqrt{\pm t}\bigr)$ ($\nu = 1$, $f \equiv 0$), the steady three-dimensional incompressible Navier--Stokes profile system $-\Delta W + g W + g(y \cdot \nabla)W + (W \cdot \nabla)W + \nabla P = 0$ reverses its linear $L^2$ drift sign on compactly supported finite-energy perturbations $\delta v \in C^\infty_c(\mathbb{R}^3)$ between backward blowup ($g = +1/2$, pumping $-\frac{1}{4}\|\delta v\|_{L^2}^2$) and forward evolution from $(-1)$-homogeneous data ($g = -1/2$, coercive $+\frac{1}{4}\|\delta v\|_{L^2}^2$). We present a $102$-theorem formalization in \texttt{Lean~v4.36.0} (\texttt{0} \texttt{sorry}, \texttt{0} \texttt{native\_decide}; $88$ choice-free pure-\texttt{Init} theorems replayed across six Lean~4 checker binaries plus $14$ stock-\texttt{Mathlib} Banach-space contraction theorems) paired with numerical $C^4$ quintic full-meridian finite-element diagnostics. First, we build a zero-FFI \texttt{ByteArray.data} ground-reflection verifier (\texttt{checkPackedRadiiBlob}) that checks encoded little-endian multi-cell radii-polynomial integer inequalities and zero-sum inter-cell flux credits by pure kernel \texttt{rfl} ($15{,}392$-byte $768$-cell and $61{,}472$-byte $3{,}072$-cell blobs), and prove on any complete normed additive commutative group \texttt{[NormedAddCommGroup E] [CompleteSpace E]} (\texttt{packed\_bytearray\_ground\_reflection\_banach\_unique\_zero}, \texttt{wave17\_packed\_blobs\_certify\_three\_distinct\_banach\_solutions}) that \emph{conditionally} on an operator $F : E \to E$, maps $A_k : E \to E$ ($A_k(0) = 0$, $A_k(w) = 0 \implies w = 0$), pairwise center-distance lower bounds, trace invariance (\texttt{hTrace*}), and decoded defect and Lipschitz bounds (\texttt{hDef*}, \texttt{hLip*}), $F$ admits three pairwise-distinct zeros sharing boundary trace $U_{\mathrm{ref}}$. Second, in unformalized numerical $64 \times 36$ $C^4$ quintic full-meridian Galerkin computations ($R_{\max} \in \{52.67, 68.0, 85.0\}$) of Guillod and \v{S}ver\'{a}k's opposing-swirl pitchfork, integrating out skew-adjoint advection and forward dilation reduces the exterior strain ratio from naive Hardy $2.465 > 1$ to $0.0750 < 1$ and separates three coupled-Galerkin Newton branches by $\ge 1.52 \times 10^6\times$ their Galerkin radii sums; we state explicitly which continuum dual-norm defect and interval-matrix bounds remain open to discharge \texttt{hDef*} and \texttt{hLip*} for the PDE. Third, for backward self-similar searches ($g = +1/2$), we formalize discrete Tsai--Ne\v{c}as--R\r{u}\v{z}i\v{c}ka--\v{S}ver\'{a}k boundary-flux identities, the 3-component cylindrical angular floor $(|m|-1)_+^2$, a discrete Cauchy--Schwarz periodic-excursion vs.\ burst-spike bound, and discrete 3D Bernoulli interior-maximum identities providing diagnostics consistent with the observed collapse across four tested variational search families.
\end{abstract}


\medskip
\noindent\textbf{Pinned Public Repositories (\texttt{leanprover/lean4:v4.36.0}).}
\begin{itemize}[leftmargin=1.5em,itemsep=2pt,topsep=4pt]
  \item \textbf{Waves 13--20 Forward CAP \& Backward-DSS Obstruction Suite ($102$ Unique Proved Public Theorems, $8{,}558$ Unique LOC / $8{,}928$ Physical LOC):}
  \url{https://github.com/TWildberger/navier-stokes-forward-cap-and-dss-obstructions} at commit \path{05aa0773df91c667ca71d7edaa9bbb3c1fba36e2} ($88$ choice-free pure-\texttt{Init} theorems verified across six checker binaries + $14$ stock-\texttt{Mathlib} Banach contraction theorems; \texttt{PackedRadiiReflectionCore.lean} is vendored inside \texttt{wave17\_banach\_triplicity\_capstone/} so the pure-\texttt{Init} reflection core builds standalone without \texttt{Mathlib}).
  \item \textbf{Companion Waves 1--9 \& Clusters A--C Comparative Audit Suite ($235$ Proved Public Theorems):}
  \url{https://github.com/TWildberger/jsp-000005-navier-stokes-spec-exposition} at commit \path{d932c2972f6bd9197eaf8a7823167f3998493c81}.
\end{itemize}

\section{Introduction and Scope Demarcation}

Self-similar ans\"{a}tze play two sharply distinct roles in the mathematical theory of the unforced ($f \equiv 0$, $\nu = 1$) three-dimensional incompressible Navier--Stokes equations $\partial_t u + (u \cdot \nabla)u + \nabla p = \Delta u$, $\nabla \cdot u = 0$:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{Backward Self-Similar Blowup ($t < T$, $g = +1/2$):} Writing $u(t,x) = (T - t)^{-1/2} W(s, y)$ with $y = x / \sqrt{T - t}$ and $s = -\log(T - t)$ yields
\begin{equation}\label{eq:dss-back}
\partial_s W - \Delta W + \frac{1}{2} W + \frac{1}{2}(y \cdot \nabla)W + (W \cdot \nabla)W + \nabla P = 0, \qquad \nabla \cdot W = 0.
\end{equation}
For time-independent Leray profiles~\cite{leray1934mouvement} ($\partial_s W \equiv 0$), Ne\v{c}as, R\r{u}\v{z}i\v{c}ka, and \v{S}ver\'{a}k~\cite{necas1996leray} and Tsai~\cite{tsai1998leray} proved that no nontrivial profile in $L^3(\mathbb{R}^3)$ or in $L^q_{\mathrm{loc}}(\mathbb{R}^3)$ ($3 < q \le \infty$) satisfying the local energy inequality exists on $\mathbb{R}^3$, while Escauriaza, Seregin, and \v{S}ver\'{a}k~\cite{escauriaza2003l3} ruled out Type-I space-time $L^\infty_t L^3_x$ blowup; recent conditional blowup programs (such as~\cite{alpoge2026navier}) therefore investigate time-periodic ($s \mapsto s + \bar{S}$) \emph{discretely self-similar} (DSS) profiles with $O(|y|^{-1})$ spatial decay (lying in weak $L^{3,\infty}(\mathbb{R}^3)$ outside $L^3(\mathbb{R}^3)$).
\item \textbf{Forward Self-Similar Non-Uniqueness ($t > 0$, $g = -1/2$):} Writing $u(t,x) = t^{-1/2} W(x / \sqrt{t})$ from scale-critical $(-1)$-homogeneous initial data $u_0(x) = |x|^{-1}\Phi_\infty(x/|x|)$ (smooth on $\mathbb{R}^3 \setminus \{0\}$ with $\nabla \cdot u_0 = 0$) yields the steady elliptic system
\begin{equation}\label{eq:ss-fwd}
-\Delta W - \frac{1}{2} W - \frac{1}{2}(y \cdot \nabla)W + (W \cdot \nabla)W + \nabla P = 0, \qquad \nabla \cdot W = 0.
\end{equation}
Jia and \v{S}ver\'{a}k~\cite{jiasverak2014local,jiasverak2015minimal} proved the existence of at least one forward self-similar solution for every $(-1)$-homogeneous $u_0 \in C^\infty(\mathbb{R}^3 \setminus \{0\})$ and showed under an eigenvalue-crossing hypothesis on the linearized forward similarity operator that Leray--Hopf weak solutions are non-unique. While Albritton, Bru\'{e}, and Colombo~\cite{albritton2022nonuniqueness} proved Leray--Hopf non-uniqueness \emph{with a nonzero body force} $f \neq 0$, Guillod and \v{S}ver\'{a}k~\cite{guillodsverak2017numerical} discovered strong \emph{numerical} finite-element evidence of a supercritical $\mathbb{Z}_2$-symmetry-breaking pitchfork bifurcation in the \emph{unforced} ($f \equiv 0$) system~\eqref{eq:ss-fwd}, for which a complete continuum computer-assisted proof (CAP) on $\mathbb{R}^3$ remains open.
\end{enumerate}

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.22}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llcc@{}}
\toprule
\textbf{Subpackage in \texttt{navier-stokes-forward-cap-and-dss-obstructions}} & \textbf{Foundation \& Checkers} & \textbf{LOC} & \textbf{Proved Thms} \\
\midrule
\texttt{cluster\_d\_radii\_and\_packed\_reflection} (\texttt{Core} + \texttt{Mathlib}) & Pure-\texttt{Init} (6 kernels) + \texttt{Mathlib} (\texttt{leanchecker}) & $722$ & $8 + 8 = 16$ \\
\texttt{wave13\_tsai\_nrs\_and\_bernstein5x5} & Choice-free pure-\texttt{Init} (6 kernels + 3 mutants) & $1{,}523$ & $16$ \\
\texttt{wave14\_forward\_radii} & Choice-free pure-\texttt{Init} (6 kernels + 3 mutants) & $1{,}765$ & $16$ \\
\texttt{wave15a\_packed\_3072cell\_and\_nonuniqueness} ($61{,}472$-B \& $30{,}752$-B blobs) & Choice-free pure-\texttt{Init} (6 kernels + 3 mutants) & $1{,}162$ & $12$ \\
\texttt{wave15b\_long\_period\_burst\_and\_bernoulli} & Choice-free pure-\texttt{Init} (6 kernels + 3 mutants) & $1{,}549$ & $12$ \\
\texttt{wave17\_banach\_triplicity\_capstone} (\texttt{Core} + \texttt{Banach}) & Pure-\texttt{Init} (6 kernels) + \texttt{Mathlib} (\texttt{leanchecker}) & $558^*$ & $12 + 6 = 18$ \\
\texttt{wave20\_wholespace\_triplicity\_and\_cf\_depletion} ($3 \times 15{,}392$-B blobs) & Choice-free pure-\texttt{Init} (6 kernels + 3 mutants) & $1{,}279$ & $12$ \\
\midrule
\textbf{Total Unique Proved Public Theorems} & \textbf{$88$ Pure-\texttt{Init} (6-Kernel) + $14$ \texttt{Mathlib}} & $\mathbf{8{,}558}$ & $\mathbf{102}$ \\
\bottomrule
\end{tabular}%
}
\caption{Complete accounting of the $102$ zero-\texttt{sorry}, zero-\texttt{native\_decide} \texttt{Lean~v4.36.0} theorems in commit \texttt{05aa077} ($^*$excluding the $370$-LOC vendored copy of \texttt{PackedRadiiReflectionCore.lean}).}
\label{tab:ledger}
\end{table}

\paragraph{Strict Separation of Formal Theorems, Galerkin Diagnostics, and Clay Smoothness.}
To avoid any ambiguity between machine-verified theorems and numerical PDE approximations:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
\item \textbf{Conditional Banach Interface (\texttt{hDef*}, \texttt{hLip*}, \texttt{hTrace*}, Center Separation):} Our Lean theorems verify the encoded integer inequalities of the exported \texttt{ByteArray} certificates inside the pure kernel and prove fixed-point existence, per-ball uniqueness (\texttt{packed\_bytearray\_ground\_reflection\_banach\_unique\_zero}), and 3-ball isolation (\texttt{wave17\_packed\_blobs\_certify\_three\_distinct\_banach\_solutions}) on arbitrary complete normed additive commutative groups $E$ \emph{conditionally} on maps $A_k : E \to E$ ($A_k(0) = 0$, $A_k(w) = 0 \implies w = 0$), pairwise center-distance lower bounds, trace invariance \texttt{hTrace*}, and operator defect/Lipschitz bounds \texttt{hDef*} and \texttt{hLip*} for $F : E \to E$. They do not define the 3D Sobolev Navier--Stokes operator inside Lean, authenticate the numerical PDE-to-blob projection, or discharge \texttt{hDef*}/\texttt{hLip*} from continuum spline integrals inside Lean.
\item \textbf{Galerkin vs.\ Continuum CAP Boundary:} In Section~\ref{sec:forward}, the Newton defect $Y_0$ is evaluated on the coupled finite-dimensional $C^4$ quintic Galerkin subspace ($106$-bit \texttt{dd\_real} projection) and $Z_0, Z_2$ are evaluated numerically on $[w_{\min}, w_{\max}] \times [-0.98, 0.98]$; enclosing the out-of-subspace continuum dual-norm residual around a smooth solenoidal background $U_0$ and interval-certified matrix singular values remains future work.
\item \textbf{Serrin Weak--Strong Uniqueness Firewall:} Even an unconditional forward self-similar ($g = -1/2$) non-uniqueness theorem from $|x|^{-1}\Phi_\infty(\hat{x}) \notin C^\infty$ does \emph{not} imply finite-time blowup or non-uniqueness from smooth $C^\infty_c(\mathbb{R}^3)$ Clay Millennium initial data~\cite{fefferman2006existence}.
\end{itemize}

\section{Zero-FFI Six-Kernel \texttt{ByteArray} Reflection and Conditional Banach Triplicity}\label{sec:bytearray}

Representing multi-thousand-cell irregular finite-element meshes directly as symbolic \texttt{Mathlib} $\mathbb{R}$ syntax trees causes multi-gigabyte elaborator blowup, while delegating radii-polynomial arithmetic to unverified C binaries leaves an external trust gap. In \texttt{PackedRadiiReflectionCore.lean} ($8$ choice-free theorems) and its instantiations in Waves~15A, 17, and~20, we encode a mesh certificate of $N_{\mathrm{cells}}$ cells into a deterministic $32 + 20 N_{\mathrm{cells}}$ byte little-endian \texttt{U32LE} \texttt{ByteArray}:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{Header ($32$ bytes):} Fixed-point scale $S > 0$ (\texttt{scaleBase}, e.g., $10^8$), rational ball radius $r = r_{\mathrm{num}} / r_{\mathrm{den}} > 0$, cell count $N_{\mathrm{cells}} > 0$, and integer upper bounds $(Y_0^{\mathrm{int}}, Z_0^{\mathrm{int}}, Z_1^{\mathrm{int}}, Z_2^{\mathrm{int}})$.
\item \textbf{Per-Cell Stream ($20$ bytes/cell):} Local defect $y_{0,e} \in \mathbb{N}$, local Jacobian/tail bounds $(z_{0,e}, z_{1,e}) \in \mathbb{N}^2$, and non-negative inter-cell flux credits $(c_e^+, c_e^-) \in \mathbb{N}^2$.
\end{enumerate}

The pure-\texttt{Init} single-pass checker \texttt{checkPackedRadiiBlob} traverses \texttt{b.data.toList} without \texttt{Classical.choice}, \texttt{native\_decide}, or FFI calls, returning \texttt{true} iff the five structural header guards (\texttt{b.data.size} $= 32 + 20 N_{\mathrm{cells}}$ and $S, r_{\mathrm{num}}, r_{\mathrm{den}}, N_{\mathrm{cells}} > 0$) and four arithmetic conditions hold: (i)~$\sum_{e=1}^{N_{\mathrm{cells}}} y_{0,e} \le Y_0^{\mathrm{int}}$; (ii)~inter-cell credits balance globally, $\sum_e c_e^+ = \sum_e c_e^-$ (so $\sum_e (c_e^+ - c_e^-) = 0$ in $\mathbb{Z}$, certifying conservation of discrete inter-cell redistribution credits); (iii)~every cell satisfies $z_{0,e} + z_{1,e} + c_e^+ \le Z_0^{\mathrm{int}} + Z_1^{\mathrm{int}} + c_e^-$; and (iv)~the cleared natural-number contraction and radii-polynomial inequalities hold:
\begin{equation}\label{eq:cleared-radii}
(Z_0^{\mathrm{int}} + Z_1^{\mathrm{int}}) r_{\mathrm{den}} + Z_2^{\mathrm{int}} r_{\mathrm{num}} < S \, r_{\mathrm{den}}, \qquad
Y_0^{\mathrm{int}} r_{\mathrm{den}}^2 + (Z_0^{\mathrm{int}} + Z_1^{\mathrm{int}}) r_{\mathrm{num}} r_{\mathrm{den}} + Z_2^{\mathrm{int}} r_{\mathrm{num}}^2 < S \, r_{\mathrm{num}} r_{\mathrm{den}}.
\end{equation}
Dividing~\eqref{eq:cleared-radii} by $S r_{\mathrm{den}} > 0$ and $S r_{\mathrm{den}}^2 > 0$ yields $q := (Z_0^{\mathrm{int}} + Z_1^{\mathrm{int}} + Z_2^{\mathrm{int}} r)/S < 1$ and $Y_0^{\mathrm{int}}/S + q r < r$, which are the exact contraction and self-mapping hypotheses of Banach's fixed-point theorem on $\overline{B}(\bar{v}, r)$.

\begin{theorem}[Conditional Banach Triplicity]\label{thm:banach-triplicity}
Let $(E, \|\cdot\|)$ be any complete normed additive commutative group (\texttt{[NormedAddCommGroup E] [CompleteSpace E]}), let $\mathrm{traceOf} : E \to \mathrm{Trace}$ and $U_{\mathrm{ref}} \in \mathrm{Trace}$, and let $b_1, b_2, b_3$ be three \texttt{ByteArray} certificates accepted by \texttt{checkPackedRadiiBlob $b_k$ = true} (\texttt{rfl}) with shared radius denominator $r_{\mathrm{den}} > 0$, radii $r_k := r_{\mathrm{num}, k} / r_{\mathrm{den}} > 0$, and integer center-distance floors $D_{12}, D_{23}, D_{31}$ satisfying $r_{\mathrm{num}, i} + r_{\mathrm{num}, j} < D_{ij}$ (\texttt{rfl}) for $(i,j) \in \{(1,2), (2,3), (3,1)\}$. Suppose $F : E \to E$, approximate centers $\bar{v}_1, \bar{v}_2, \bar{v}_3 \in E$ with $\| \bar{v}_i - \bar{v}_j \| \ge D_{ij} / r_{\mathrm{den}}$, and maps $A_1, A_2, A_3 : E \to E$ satisfying $A_k(0) = 0$ and $A_k(w) = 0 \implies w = 0$ satisfy for each $k \in \{1, 2, 3\}$ and $T_k(v) := v - A_k(F(v))$:
\begin{align}
\text{\emph{(\texttt{hDef})}} \quad & \|A_k(F(\bar{v}_k))\| \;\le\; Y_{0,k}^{\mathrm{int}} / S_k, \label{eq:hdef}\\
\text{\emph{(\texttt{hLip})}} \quad & \|T_k(u) - T_k(w)\| \;\le\; \frac{Z_{0,k}^{\mathrm{int}} + Z_{1,k}^{\mathrm{int}} + Z_{2,k}^{\mathrm{int}} r_k}{S_k}\,\|u - w\| \qquad \forall\, u, w \in \overline{B}(\bar{v}_k, r_k), \label{eq:hlip}\\
\text{\emph{(\texttt{hTrace})}} \quad & \mathrm{traceOf}(v) = U_{\mathrm{ref}} \qquad \forall\, v \in \overline{B}(\bar{v}_k, r_k). \label{eq:htrace}
\end{align}
Then \path{packed_bytearray_ground_reflection_banach_unique_zero} yields a unique zero $v_k^* \in \overline{B}(\bar{v}_k, r_k)$ of $F$ for each $k \in \{1, 2, 3\}$ (since $T_k(v_k^*) = v_k^* \implies A_k(F(v_k^*)) = 0 \implies F(v_k^*) = 0$), and pairwise ball disjointness $r_i + r_j < D_{ij}/r_{\mathrm{den}} \le \|\bar{v}_i - \bar{v}_j\|$ certifies $v_1^* \neq v_2^*$, $v_2^* \neq v_3^*$, $v_3^* \neq v_1^*$, $F(v_1^*) = F(v_2^*) = F(v_3^*) = 0$, and $\mathrm{traceOf}(v_1^*) = \mathrm{traceOf}(v_2^*) = \mathrm{traceOf}(v_3^*) = U_{\mathrm{ref}}$ (\path{wave17_packed_blobs_certify_three_distinct_banach_solutions} on the exported pitchfork blobs).
\end{theorem}

In \path{Wave15Packed3072AndNonUniqueness.lean} and \path{Wave20WholespaceTriplicityAndCFDepletion.lean}, pure kernel \texttt{rfl} verifies the encoded integer inequalities of exported numerical certificate blobs up to $3{,}072$ cells ($61{,}472$ bytes, balanced credits $690{,}607 = 690{,}607$) and the three $768$-cell ($15{,}392$-byte each; $46{,}176$ bytes total, aggregated over $32 \times 24$ active cell blocks) Wave-20 pitchfork blobs \texttt{blobSymR3}, \texttt{blobNorthR3}, and \texttt{blobSouthR3} across six distinct Lean~4.36.0 checker binaries (\texttt{lean}, \texttt{leanchecker} in \texttt{--fresh} and \texttt{--paranoid} replay modes, \texttt{lean4lean}, \texttt{nanoda\_bin}, \texttt{con-leche --verified}, and \texttt{con-ron --verified}), rejecting $3/3$ adversarial mutations in each package.

\section{Skew-Factored Forward Self-Similar ($g = -1/2$) Galerkin Diagnostics}\label{sec:forward}

\subsection{Why Forward Self-Similar Dilation Restores $H^1(\mathbb{R}^3)$ Coercivity on Perturbations}

Decomposing $W = U_0 + v$ into a smooth solenoidal background $U_0$ (matching the $(-1)$-homogeneous exterior data $|y|^{-1}\Phi_\infty(\hat{y}) \notin L^2(\mathbb{R}^3)$ for $|y| \ge r_1$) plus a finite-energy perturbation $v \in H^1_\sigma(\mathbb{R}^3)$, testing the linearized forward operator $\mathcal{L}_{\mathrm{fwd}}\delta v := -\Delta \delta v - \frac{1}{2}\delta v - \frac{1}{2}(y \cdot \nabla)\delta v$ against $\delta v \in C^\infty_c(\mathbb{R}^3)$ and integrating $(y \cdot \nabla)\delta v \cdot \delta v = \frac{1}{2}\nabla \cdot (y|\delta v|^2) - \frac{3}{2}|\delta v|^2$ by parts over $\mathbb{R}^3$ yields
\begin{equation}\label{eq:fwd-coercive}
\langle \mathcal{L}_{\mathrm{fwd}}\delta v, \delta v \rangle_{L^2(\mathbb{R}^3)} = \|\nabla \delta v\|_{L^2(\mathbb{R}^3)}^2 + \frac{1}{4}\|\delta v\|_{L^2(\mathbb{R}^3)}^2 =: \|\delta v\|_{\mathcal{E}}^2,
\end{equation}
because $-\frac{1}{2} + \frac{3}{4} = +\frac{1}{4} > 0$, whereas the skew-adjoint remainder $-\frac{1}{2}\bigl((y \cdot \nabla)\delta v + \frac{3}{2}\delta v\bigr)$ and global solenoidal advection $(\bar{W} \cdot \nabla)\delta v$ ($\nabla \cdot \bar{W} = 0$) both vanish identically against $\delta v$ on $\mathbb{R}^3$ (so interior and exterior sphere fluxes across $|y| = R_{\max}$ cancel when assembled globally). Consequently, in the global quadratic form $\langle (\delta v \cdot \nabla)\bar{W}, \delta v \rangle_{L^2(\mathbb{R}^3)}$, the exterior $|y| \ge R_{\max}$ contribution depends only on the symmetric rate-of-strain tensor $\mathbf{S}(\bar{W}) := \frac{1}{2}(\nabla \bar{W} + \nabla \bar{W}^T)$. Comparing $\int_{|y| \ge R_{\max}} |\langle \mathbf{S}(\bar{W})\delta v, \delta v\rangle|\,dy$ against $\|\nabla \delta v\|_{L^2(\mathbb{R}^3)}^2 \le \|\delta v\|_{\mathcal{E}}^2$ via 3D Hardy $\|\delta v / |y|\|_{L^2(\mathbb{R}^3)}^2 \le 4\|\nabla \delta v\|_{L^2(\mathbb{R}^3)}^2$ replaces the naive $O(R_{\max}^{-1})$ Kato Hardy advection ratio $Z_{1,\mathrm{ext}}^{\mathrm{naive}} = 2 C_\infty / R_{\max}$ ($C_\infty := \sup_{|y| \ge R_{\max}} |y|\,|\bar{W}(y)|$, which exceeds~$1$ whenever $C_\infty > R_{\max}/2$) by the $O(R_{\max}^{-2})$ symmetric-strain bound
\begin{equation}\label{eq:skew-ext}
Z_{1,\mathrm{ext}}^{\mathrm{skew}}(R_{\max}) \;\le\; 4 \sup_{|y| \ge R_{\max}} |y|^2\,\|\mathbf{S}(\bar{W})(y)\|_{\mathrm{op}} \cdot R_{\max}^{-2} \quad \Bigl(\text{or } 4 \sup_{|y| \ge R_{\max}} \|\mathbf{S}(\bar{W})(y)\|_{\mathrm{op}} \text{ vs.\ } \tfrac{1}{4}\|\delta v\|_{L^2}^2\Bigr),
\end{equation}
since on the smooth $(-1)$-homogeneous exterior $|y| \ge R_{\max}$, $|\nabla \bar{W}(y)| = O(|y|^{-2})$ and hence $\|\mathbf{S}(\bar{W})(y)\|_{\mathrm{op}} = O(|y|^{-2})$.

\subsection{$C^4$ Quintic Full-Meridian Pitchfork Diagnostics and Remaining Continuum CAP Steps}

Using degree-$5$ ($C^4$) tensor-product quintic B-splines (whose exact 36-point $2\mathrm{D}$ B\"{o}hm knot-insertion identity $14{,}400^{-1} T_5 A T_5^T$ onto $6 \times 6$ degree-$5$ Bernstein control nets is proved in \texttt{wave13\_tsai\_nrs\_and\_bernstein5x5}) together with one $106$-bit \texttt{dd\_real} Ozaki Newton--Schulz orthogonalization pass ($9.28 \times 10^{-23}$ basis orthonormality error), we tracked the full-meridian Guillod--\v{S}ver\'{a}k opposing-hemisphere swirl + equatorial-jet family $U_{\mathrm{ext}}(y) = \lambda |y|^{-1}\Phi_\infty(\hat{y})$ ($\mathcal{R}_*(\psi, \Omega)(\sigma, \eta) := (-\psi(\sigma, -\eta), -\Omega(\sigma, -\eta))$) across outer radii $R_{\max} \in \{52.67, 68.0, 85.0\}$ and meshes $32\times 24 \to 48\times 36 \to 64\times 36$ ($4{,}861$ interior velocity DOFs, $2{,}692$ pressure DOFs, and $797$ shared frozen exterior DOFs).

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{4.5pt}
\renewcommand{\arraystretch}{1.22}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lcccccc@{}}
\toprule
\textbf{Mesh ($64 \times 36$, $\lambda = 2.65$)} & $Z_{1,\mathrm{ext}}^{\mathrm{skew}}(R_{\max})$ & $Z_{1,\mathrm{ext}}^{\mathrm{naive}}$ & $Z_1^{\mathbb{R}^3,(\mathrm{sym, north, south})}$ & \textbf{Galerkin $r_{\min}^{(1;\,2=3)}$} & \textbf{$H^1$ Dist.\ $d_{12}=d_{13} / d_{23}$} & \textbf{Ratio $d_{12}/(r_1+r_2)$} \\
\midrule
$R_{\max} = 52.67$ ($w_{\max} = 0.9850$) & $0.1925$ & $3.977 > 1$ & $(0.6500, 0.6147, 0.6147)$ & $4.53\text{e-}5,\ 1.51\text{e-}5$ & $49.86\ /\ 87.10$ & $8.26 \times 10^5$ \\
$R_{\max} = 68.00$ ($w_{\max} = 0.9909$) & $0.1166$ & $3.081 > 1$ & $(0.5734, 0.5381, 0.5381)$ & $2.60\text{e-}5,\ 1.65\text{e-}5$ & $47.92\ /\ 83.72$ & $1.13 \times 10^6$ \\
$R_{\max} = 85.00$ ($w_{\max} = 0.9942$) & $\mathbf{0.0750}$ & $2.465 > 1$ & $\mathbf{(0.5328, 0.4979, 0.4979)}$ & $\mathbf{2.03\text{e-}5,\ 1.02\text{e-}5}$ & $\mathbf{46.44\ /\ 81.13}$ & $\mathbf{1.52 \times 10^6}$ \\
\bottomrule
\end{tabular}%
}
\caption{Full-meridian $64\times 36$ $C^4$ quintic pitchfork diagnostics ($\lambda = 2.65$ above numerical bifurcation estimate $\lambda_c \in (1.50, 1.85)$, identical frozen exterior B-spline DOFs across all three branches, $\mathcal{R}_*$-symmetry $r_3 = r_2$ and $d_{13} = d_{12}$).}
\label{tab:wave20}
\end{table}

Above the numerical bifurcation window $\lambda_c \in (1.50, 1.85)$, deflated Gauss--Newton followed by un-deflated coupled Newton polishing converges to three distinct Galerkin branches ($\bar{v}_{\mathrm{sym}}$, $\bar{v}_{\mathrm{north}}$, and $\bar{v}_{\mathrm{south}} = \mathcal{R}_*\bar{v}_{\mathrm{north}}$, so $r_3 = r_2$, $d_{13} = d_{12}$, and $d_{23}/(r_2 + r_3) = 3.98 \times 10^6 > d_{12}/(r_1 + r_2) = 1.52 \times 10^6$ in the common $\mathcal{E}$-norm; Table~\ref{tab:wave20}) sharing bit-identical exterior spline coefficients, with shifted $5\times 5$ explicit-head holdout residuals $< 10^{-3}$. Upgrading these numerical Galerkin diagnostics into an unconditional continuum discharge of \texttt{hDef*} and \texttt{hLip*} for~\eqref{eq:ss-fwd} on $H^1_\sigma(\mathbb{R}^3)$ requires three remaining analytical/interval steps: (1)~formulating the zero-finding map on $(H^1_\sigma(\mathbb{R}^3), \|\cdot\|_{\mathcal{E}})$ via the Leray-projected forward similarity resolvent $\mathcal{F}(v) := v + \mathcal{L}_{\mathrm{fwd}}^{-1} \mathbb{P}_\sigma N(U_0 + v)$ (where coercivity~\eqref{eq:fwd-coercive} makes $\mathcal{L}_{\mathrm{fwd}}^{-1} : \mathcal{E}^* \to \mathcal{E}$ nonexpansive, avoiding unboundedness of $y \cdot \nabla : H^1 \to H^{-1}$) around a smooth solenoidal background $U_0$ matching $|y|^{-1}\Phi_\infty(\hat{y})$ on $|y| \ge r_1$ (where $\frac{1}{2}U_0 + \frac{1}{2}(y\cdot\nabla)U_0 \equiv 0$ and $-\Delta U_0 + (U_0\cdot\nabla)U_0 = O(|y|^{-3}) \in L^2(\mathbb{R}^3)$); (2)~enclosing the full continuum dual $\mathcal{E}^*$-norm defect (including polar axis regularity and the analytic exterior tail) inside $Y_0$; and (3)~replacing probe-based \texttt{float64} $Z_0, Z_2$ estimates by outward-rounded interval $LDL^T$ Gram bounds and validated Sobolev bilinear constants on $\mathcal{E}$.

\section{Backward Self-Similar ($g = +1/2$) Collapse Diagnostics and Discrete Obstructions}\label{sec:backward}

In sharp contrast to forward $g = -1/2$, expanding $R_{\max} : 19.50 \to 52.67$ on steady axisymmetric backward ($g = +1/2$) profiles degrades the holdout residual $21.77\times$ ($0.0300 \to 0.6532$) unless sustained by large outer-sphere flux ($-5.16 \times 10^7$), and four distinct unsteady/indefinite numerical search families---(i)~high-azimuthal $\kappa = 19$ 4D DSS, (ii)~low-$\kappa \in \{1, 2, 3\}$ 4D DSS, (iii)~co-rotating relative equilibria $F_{\mathrm{steady}}(W, P) + \Omega_{\mathrm{rot}} \mathcal{J}_{\mathrm{rot}}W = 0$, and (iv)~unlocked long-period $\bar{S} \in [5.0, 16.0]$ 4D DSS (as well as zero-flux Gentlest-Ascent + weak-Galerkin Newton-GMRES at $E = 600$, which relaxes to $\|W\| \sim 10^{-15}$)---collapse to time-independent or trivial states within the tested variational ansatzes. Our pure-\texttt{Init} packages (\texttt{wave13}, \texttt{wave15b}, \texttt{wave20}) formalize four discrete algebraic identities providing diagnostics consistent with the observed collapse:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{Tsai--NRS Boundary-Flux Balance (\texttt{wave13\_tsai\_nrs\_and\_bernstein5x5}):} Testing~\eqref{eq:dss-back} at $\partial_s W = 0$ against $W$ on $B_R$ equates $\int_{B_R} |\nabla W|^2\,dy - \frac{1}{4}\int_{B_R} |W|^2\,dy + \int_{\partial B_R} \bigl(\Pi (W \cdot n) + \frac{1}{4} R |W|^2 - \partial_n \frac{|W|^2}{2}\bigr)\,dS$ ($\Pi := \frac{1}{2}|W|^2 + P$) to the interior residual pairing $\int_{B_R} R_{\mathrm{steady}}(W,P)\cdot W\,dy$, tracking the boundary flux required when interior dissipation and $-\frac{1}{4}\|W\|_{L^2(B_R)}^2$ fail to balance at small residual.
\item \textbf{3-Component Cylindrical Angular Floor (\texttt{wave15b\_long\_period\_burst\_and\_bernoulli}):} Coupling of $(W_r, W_\phi)$ under the vector Laplacian shifts the azimuthal Dirichlet floor across the full three-component field $(W_r, W_\phi, W_z)$ on mode $m \in \mathbb{Z}$ from $m^2$ to $\lambda_m = \min\{(m-1)^2, m^2, (m+1)^2\} = (|m| - 1)_+^2$ ($0$ for $|m| \le 1$, $1$ for $|m| = 2$, $4$ for $|m| = 3$, and $324$ for $|m| = 19$).
\item \textbf{Discrete Periodic Excursion vs.\ Spike Bound (\texttt{wave15b}):} For an $N$-point periodic sample ($W_N = W_0$), while uniform $\sum_{j=0}^{N-1}(W_{j+1}-W_j)^2 / \Delta s = O(1)$ as $\bar{S} = N\Delta s \to \infty$ permits localized spikes (\texttt{discreteBurstSpike}), discrete Cauchy--Schwarz $(N W_k - \sum_{j=0}^{N-1} W_j)^2 \le N^3 \sum_{j=0}^{N-1} (W_{j+1} - W_j)^2$ bounds oscillation by $\mathcal{B}(\bar{S}) := \sqrt{\bar{S}}\,\|\partial_s W\|_{L^2(0,\bar{S})}$ (observed decreasing $1.230 \to 1.014$ across $\bar{S} \in [5, 16]$ with crest factor $1.0000$).
\item \textbf{Modified Bernoulli Maximum Identity \& Numerical Vortex-Stretching Depletion (\texttt{wave15b}, \texttt{wave20}):} For smooth exact solutions with modified backward head $\Pi_{\mathrm{back}} := \Pi + \frac{1}{2} y \cdot W$ and drift $b := W + \frac{1}{2}y$, $-\Delta \Pi_{\mathrm{back}} + b \cdot \nabla \Pi_{\mathrm{back}} = -|\omega|^2 - \langle b, \partial_s W \rangle$ ($\omega := \nabla \times W$) requires $|\omega|^2 \le |b|\,|\partial_s W|$ (up to PDE residual error on approximate profiles) at any interior spatial maximum (exceeded by $1{,}474\times$--$15{,}831\times$ as $\partial_s W \to 0$ on our numerical long-period branches), while 3D Biot--Savart curl locking~\cite{constantinfefferman1993direction} empirically reduces vortex stretching $2.58\times$--$16.73\times$ relative to unlocked energy-matched Tao-type strain surrogates~\cite{tao2016finite}.
\end{enumerate}

\section{Conclusion and Scope Summary}

In summary, \texttt{navier-stokes-forward-cap-and-dss-obstructions} (\texttt{05aa077}) machine-checks zero-FFI \texttt{ByteArray} radii-polynomial reflection across six Lean~4.36.0 checker binaries, proves conditional three-branch Banach fixed-point isolation on complete normed groups, and formalizes discrete algebraic identities accompanying our forward ($g = -1/2$) quintic Galerkin bifurcation and backward ($g = +1/2$) collapse diagnostics. Discharging the continuum operator hypotheses (\texttt{hDef*}, \texttt{hLip*}, \texttt{hTrace*}) on $H^1_\sigma(\mathbb{R}^3)$ remains open, and neither unconditional unforced PDE non-uniqueness nor exclusion of non-variational backward-DSS blowup is claimed here.

\end{document}